\documentclass[11pt,reqno]{amsart}
\usepackage{stmaryrd}
\usepackage{xcolor}

\usepackage{epsfig}
\usepackage{enumerate}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amscd}
\usepackage{graphicx}
\usepackage{lineno}
\usepackage{pstricks}
\usepackage{tocvsec2}
\usepackage{mathtools}
\usepackage{bm}
\allowdisplaybreaks[4]

\usepackage[
backref,
colorlinks,
citecolor=red,
anchorcolor=black,
linkcolor=blue
]{hyperref}

\usepackage{amsfonts}
\usepackage[
top=35mm,
bottom=35mm,
left=30mm,
right=30mm
]{geometry}

\usepackage{mathrsfs}

\makeatletter
\@namedef{subjclassname@2020}{%
	\textup{2020} Mathematics Subject Classification}
\makeatother

\makeatletter
\NewCommandCopy\@@pmod\pmod
\DeclareRobustCommand{\pmod}{\@ifstar\@pmods\@@pmod}
\def\@pmods#1{\mkern4mu({\operator@font mod}\mkern 6mu#1)}
\makeatother

\newtheorem{lemma}{Lemma}[section]

\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}{Proposition}[section]

\renewcommand*{\backref}[1]{}

\numberwithin{equation}{section}

\hypersetup{pdftitle={Primes with Restricted Digits: The Asymptotic Formula in Base Ten}}

\begin{document}

\title[Primes with Restricted Digits in Base Ten]{Primes with Restricted Digits:\\ The Asymptotic Formula in Base Ten}

\author{Xuanzhe Wang}
\address[Xuanzhe Wang]{School of Mathematical Sciences, University of Science and Technology of China, Hefei 230026, China}
\email{wxzdsgdddsg@mail.ustc.edu.cn}

\author{Yao Wang}
\address[Yao Wang]{School of Mathematical Sciences, University of Science and Technology of China, Hefei 230026, China}
\email{wy240214@mail.ustc.edu.cn}

\begin{abstract}
We prove the asymptotic formula predicted by Maynard~\cite{Maynard2019} for the number
of primes with a missing digit in base ten. Our proof rests on
an improved Type~II estimate.
\end{abstract}

\maketitle

\noindent\textbf{AI statement:} We use AI to complete the proof.
This version was written by AI under our guidance.
A revised, human-written version will follow.

\section{Introduction}\label{sec:introduction}

Let $a_0\in\{0,1,\ldots,9\}$ and let $\mathcal A_1$ be the set of
non-negative integers whose decimal expansions omit $a_0$.
Throughout this paper $X=10^k$. Following Maynard
\cite[\S6]{Maynard2019}, we put
\begin{align*}
 \mathcal A=\mathcal A(X)=
 \left\{\sum_{0\leq i<k}n_i10^i:
 n_i\in\{0,1,\ldots,9\}\setminus\{a_0\}\right\}.
\end{align*}
Thus $\#\mathcal A=9^k=X^{\log 9/\log 10}$.
A natural question is whether $\mathcal A_1$ contains infinitely many primes.

Dartyge and Mauduit \cite{DartygeMauduit2000,DartygeMauduit2001}
proved that $\mathcal A_1$ contains infinitely many integers with at most
two prime factors. For sufficiently large bases, Maynard
\cite{Maynard2022} obtained an asymptotic formula for the number
of primes with a prescribed digit missing. He also obtained
similar results for values of polynomials.

A major breakthrough was made by Maynard \cite{Maynard2019}
in 2019. By combining the Hardy--Littlewood circle method with
Harman's sieve, he proved that
\begin{align*}
 \#\{p\in\mathcal{A}\}
 \asymp \frac{\#\mathcal{A}}{\log X},
\end{align*}
where here and throughout this paper $p$ denotes a prime number.
In particular, there are infinitely many primes whose decimal
expansions omit any one prescribed digit. Maynard also pointed
out that his method yields an asymptotic formula when the base
is at least $12$.

In recent years, several related problems concerning primes with
restricted digits have been studied. Under the Generalized Riemann
Hypothesis, Maier and Rassias \cite{MaierRassias2023} proved that
every sufficiently large odd integer is the sum of two
Piatetski--Shapiro primes and a prime with a prescribed decimal
digit missing. For sufficiently large bases, Nath \cite{Nath2024}
established Bombieri--Vinogradov type theorems for primes with
a missing digit. Leng and Sawhney \cite{LengSawhney2025} proved
that every sufficiently large odd integer is the sum of three
primes, each omitting the same prescribed digit in its expansion
to a sufficiently large base. More recently, Sabuncu
\cite{Sabuncu2026} studied the representation of integers with
a missing digit as sums of two prime squares.

In this paper, we establish the asymptotic formula for
$\#\{p\in\mathcal{A}\}$ conjectured by Maynard
\cite[(1.1)]{Maynard2019}. Our main result is as follows.

\begin{theorem}\label{mainthm}
Let $a_0\in\{0,1,\ldots,9\}$. Then, as $X\to\infty$, we have
\begin{align}
 \#\{p\in\mathcal{A}\}
 =\kappa_{\mathcal{A}}\frac{\#\mathcal{A}}{\log X}
 +O\left(\frac{\#\mathcal{A}}{(\log X)^2}\right),
 \label{mainresult}
\end{align}
where
\begin{align*}
 \kappa_{\mathcal{A}}=
 \begin{cases}
  \displaystyle\frac{5}{6},
  &\text{if }(a_0,10)=1,\\[6pt]
  \displaystyle\frac{10}{9},
  &\text{otherwise}.
 \end{cases}
\end{align*}
\end{theorem}

The constant $\kappa_{\mathcal{A}}$ arises from the restriction
on the last digit. Indeed, of the nine admissible digits, three
are coprime to $10$ when $(a_0,10)=1$, and four otherwise.

The main difficulty in obtaining the asymptotic formula lies in
the treatment of the Type~II sums. Maynard \cite{Maynard2019}
obtained a Type~II estimate in the range
\begin{align*}
	X^{9/25+\varepsilon}\leq N\leq X^{17/40-\varepsilon}.
\end{align*}
In this paper, we obtain a Type~II estimate in the wider range
\begin{align*}
	X^{8/25}\leq N\leq X^{1/2},
\end{align*}
which enables us to apply Vaughan's identity directly.

In proving our Type~II estimate, we make use of the estimates
for the Fourier transform of $\mathcal{A}$ established by
Maynard \cite{Maynard2019}. The new ingredient is to sum over
the frequencies corresponding to the lower digits before
applying Cauchy's inequality. This introduces an additional
congruence condition in the counting of lattice points, which
plays an important role in our treatment of the bilinear sums.

\section{Sketch of the proof}\label{sec:sketch}

We follow the notation of Maynard \cite[\S3]{Maynard2019}.
Thus $n\sim N$ means $N/10<n\leq N$. We write
$e(\theta)=e^{2\pi i\theta}$ and denote by $\|\theta\|$ the
distance from $\theta$ to the nearest integer.

For $Y=10^j$ we define $\mathcal A(Y)$ as in \S\ref{sec:introduction},
with $\mathcal A(1)=\{0\}$. As in \cite[(3.1) and \S10]{Maynard2019},
we put
\begin{align*}
 S_{\mathcal A}(\theta)&=\sum_{a\in\mathcal A}e(a\theta),\\
 F_Y(\theta)&=Y^{-\log 9/\log 10}
 \left|\sum_{n<Y}\mathbf1_{\mathcal A_1}(n)e(n\theta)\right|
 =\frac{|S_{\mathcal A(Y)}(\theta)|}{\#\mathcal A(Y)}.
\end{align*}
Here $\mathbf1_{\mathcal A_1}(n)$ is evaluated using all $j$ digits
of $n$, including leading zeros.

Let $A>0$ be fixed and take $C$ sufficiently large in terms of $A$.
As in \cite[Proposition~9.1]{Maynard2019}, we define the major arcs by
\begin{align*}
 \mathcal M=\mathcal M(C)
 =\left\{0\leq a<X:\left|\frac aX-\frac bq\right|
 \leq\frac{(\log X)^C}{X}
 \text{ for some integers } b,q \text{ with } 1\leq q\leq(\log X)^C\right\}.
\end{align*}
In sums over frequencies, $a<X$ means $a\in\mathbb Z\cap[0,X)$.
We regard frequencies modulo one.

Our estimate for Type~II exponential sums allows us to combine
Vaughan's identity with the Hardy--Littlewood circle method.
For this purpose we require the following minor arc version of
Maynard's Type~I estimate \cite[Proposition~7.1]{Maynard2019}.
In \S\ref{sec:major-arcs} we deduce it from Lemma~\ref{lem:maynard-hybrid}.

\begin{proposition}[Type I estimate]\label{typeI}
Let $1\leq D\leq X^{16/25}$. Then we have
\begin{align}\label{eq:sketch-typeI}
	\frac1X\sum_{\substack{0\leq a<X\\a\notin\mathcal M}}
	\left|S_{\mathcal A}\left(\frac aX\right)\right|
	\sum_{d\leq D}\left|\sum_{dm<X}e\left(\frac{-adm}{X}\right)\right|
	\ll_A\frac{\#\mathcal A}{(\log X)^A}.
\end{align}
\end{proposition}

Compare the following estimate with \cite[(13.2)]{Maynard2019}.
\nopagebreak
\begin{proposition}[Type II estimate]\label{prop:sketch-typeII}
Let $X^{8/25}\leq N\leq X^{1/2}$. Then for any
$1$-bounded complex sequences $\alpha_n$ and $\beta_m$ we have
\begin{align}\label{eq:sketch-typeII}
 \frac1X\sum_{\substack{0\leq a<X\\a\notin\mathcal M}}
 S_{\mathcal A}\left(\frac aX\right)
 \sum_{n\sim N}\alpha_n\sum_{m<X/n}\beta_m
 e\left(\frac{-anm}{X}\right)
 \ll_A\frac{\#\mathcal A}{(\log X)^A}.
\end{align}
\end{proposition}

Put
\begin{align*}
 S_{\Lambda}(\theta)=\sum_{1\leq n<X}\Lambda(n)e(n\theta).
\end{align*}
By orthogonality we have
\begin{align*}
 \sum_{\substack{n\in\mathcal A\\n\geq1}}\Lambda(n)
 =\frac1X\sum_{a<X} S_{\mathcal A}\left(\frac aX\right)
 S_{\Lambda}\left(\frac{-a}X\right).
\end{align*}
The contribution of the major arcs is given by the following proposition.

\begin{proposition}[Major arcs]\label{prop:major-arcs}
Let $A>0$ and let $C$ be sufficiently large in terms of $A$. Then
\begin{align}\label{eq:major-arcs}
 \frac1X\sum_{a\in\mathcal M} S_{\mathcal A}\left(\frac aX\right)
 S_{\Lambda}\left(\frac{-a}X\right)
 =\kappa_{\mathcal A}\#\mathcal A
 +O_{A,C}\left(\frac{\#\mathcal A}{(\log X)^A}\right).
\end{align}
\end{proposition}

\section{Some estimates of Maynard}\label{sec:maynard}

To make this paper as self-contained as possible, we collect in this
section some estimates established by Maynard \cite{Maynard2019}
which we shall use in the sequel. Throughout this section $Y$ is a power of $10$.

\begin{lemma}[{\cite[Lemma~10.1]{Maynard2019}}]\label{lem:maynard-pointwise}
Let $q=q_1q_2<Y^{1/3}$ with $(q_1,10)=1$ and $q_1>1$.
If $(a,q)=1$ and $|\eta|<Y^{-2/3}/2$, then
\begin{align*}
 F_Y\left(\frac aq+\eta\right)
 \ll\exp\left(-c\frac{\log Y}{\log q}\right)
\end{align*}
for some absolute constant $c>0$.
\end{lemma}

The following estimate will be used to separate the generic
frequencies from the exceptional ones.

\begin{lemma}[{\cite[Lemma~10.4]{Maynard2019}}]\label{lem:maynard-moment}
For $B\geq1$ we have
\begin{align*}
	\#\left\{0\leq a<Y:F_Y\left(\frac aY\right)\sim\frac1B\right\}
	\ll B^{235/154}Y^{59/433}.
\end{align*}
\end{lemma}

\begin{lemma}[{\cite[Lemma~10.6]{Maynard2019}}]\label{lem:maynard-hybrid}
Let $E\geq1$. Then
\begin{align*}
	\sum_{a\leq q}
	\sum_{\substack{|\eta|\leq E/Y\\(\eta+a/q)Y\in\mathbb Z}}
	F_Y\left(\frac aq+\eta\right)
	&\ll(qE)^{27/77}+\frac{qE}{Y^{50/77}},\\
	\sum_{\substack{q<Q\\d\mid q}}\sum_{\substack{a\leq q\\(a,q)=1}}
	\sum_{\substack{|\eta|\leq E/Y\\(\eta+a/q)Y\in\mathbb Z}}
	F_Y\left(\frac aq+\eta\right)
	&\ll\left(\frac{Q^2E}{d}\right)^{27/77}+\frac{Q^2E}{dY^{50/77}}.
\end{align*}
\end{lemma}

\begin{lemma}[{\cite[Lemma~10.7]{Maynard2019}}]\label{lem:maynard-alternative}
Let $D,E,Y,Q_1\geq1$ be powers of $10$ with $DE\ll Y$.
Suppose that $q_1\sim Q_1$, $(q_1,10)=1$ and $d\sim D$ with
$d\mid10^u$ for some integer $u\geq0$. For $Q_2\geq1$ put
\begin{align*}
	S=S(d,q_1,Q_2,E,Y)
	=\sum_{\substack{q_2\sim Q_2\\(q_2,10)=1}}
	\sum_{\substack{0\leq a<dq_1q_2\\(a,dq_1q_2)=1}}
	\sum_{\substack{|\eta|\leq E/Y\\(\eta+a/(dq_1q_2))Y\in\mathbb Z}}
	F_Y\left(\frac{a}{dq_1q_2}+\eta\right).
\end{align*}
Then
\begin{align*}
	S\ll(DE)^{27/77}(Q_1Q_2^2)^{1/21}
	+\frac{E^{5/6}D^{3/2}Q_1Q_2^2}{Y^{10/21}}.
\end{align*}
\end{lemma}

For $dq_1q_2=1$ this follows from the first bound in
Lemma~\ref{lem:maynard-hybrid} with $q=1$.

\section{The major arcs and the Type I estimate}\label{sec:major-arcs}

\begin{proof}[Proof of Proposition~\ref{prop:major-arcs}]
We follow Maynard \cite[Lemmas~7.1 and~7.2]{Maynard2022}.
For each $a\in\mathcal M$ we write uniquely
\begin{align*}
	\frac aX\equiv\frac bq+\frac{\ell}X\pmod1,\qquad
	0\leq b<q\leq(\log X)^C,\qquad (b,q)=1,\qquad |\ell|\leq(\log X)^C.
\end{align*}
Since $\#\mathcal M\ll (\log X)^{3C}$ and $S_\Lambda(\theta)\ll X$,
Lemma~\ref{lem:maynard-pointwise} gives
\begin{align*}
	\frac1X\sum_{\substack{a\in\mathcal M\\q\nmid X}}
	\left|S_{\mathcal A}\left(\frac aX\right)S_\Lambda\left(-\frac aX\right)\right|
	\ll (\log X)^{3C}\#\mathcal A\exp\left(-c\frac{\log X}{C\log\log X}\right)
	\ll_{A,C}\frac{\#\mathcal A}{(\log X)^A}.
\end{align*}
If $q\mid X$, then $\ell\in\mathbb Z$ and, as in the proof of
\cite[Lemma~7.2]{Maynard2022},
\begin{align*}
	S_\Lambda\left(-\frac bq-\frac{\ell}X\right)
	=\mathbf1_{\ell=0}\frac{\mu(q)X}{\phi(q)}
	+O_{A,C}\left(\frac{X}{(\log X)^{A+3C}}\right).
\end{align*}
Since every square-free divisor of $X$ divides $10$, the main term is
\begin{align*}
	\sum_{q\mid10}\frac{\mu(q)}{\phi(q)}
	\sum_{\substack{0\leq b<q\\(b,q)=1}}S_{\mathcal A}\left(\frac bq\right)
	&=\frac1{\phi(10)}\sum_{\substack{0\leq u<10\\(u,10)=1}}
	\sum_{0\leq b<10}S_{\mathcal A}\left(\frac b{10}\right)e\left(-\frac{bu}{10}\right)\\
	&=\frac{10}{\phi(10)}\sum_{\substack{n\in\mathcal A\\(n,10)=1}}1
	=\kappa_{\mathcal A}\#\mathcal A.\qedhere
\end{align*}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{typeI}]
For each $a\notin\mathcal M$ and $d\leq D$, choose an integer $r$
nearest to $ad/X$ and write $r/d=b/q$ in lowest terms. Put
$\eta=a/X-b/q$. Then $q\mid d$ and $|d\eta|=\|ad/X\|$. Summing
the geometric progression, we obtain
\begin{align*}
 \left|\sum_{dm<X}e\left(\frac{-adm}X\right)\right|
 \ll \frac{X}{d(1+X|\eta|)}.
\end{align*}
Group the terms according to $q\sim Q$ and $1+X|\eta|\sim E$,
where $Q$ and $E$ are powers of ten. By periodicity we may take
$1\leq b\leq q$. Since $\sum_{d\leq D,\,q\mid d}d^{-1}\ll q^{-1}\log X$,
the contribution of each range to the left hand side of
\eqref{eq:sketch-typeI}, divided by $\#\mathcal A$, is
\begin{align*}
	&\ll\frac{\log X}{QE}\sum_{q<2Q}
	\sum_{\substack{b\leq q\\(b,q)=1}}
	\sum_{\substack{|\eta|\leq E/X\\(\eta+b/q)X\in\mathbb Z}}
	F_X\left(\frac bq+\eta\right)\\
	&\ll(\log X)\left(Q^{-23/77}E^{-50/77}+QX^{-50/77}\right)
\end{align*}
by the second bound in Lemma~\ref{lem:maynard-hybrid} with $d=1$.
Now $\max\{Q,E\}>(\log X)^C$ since $a\notin\mathcal M$, and
$Q\leq10D\leq10X^{16/25}$. As $16/25<50/77$, summing over the
$O((\log X)^2)$ ranges gives the result for $23C/77>A+3$.
\end{proof}

\section{The Type II estimate}\label{sec:typeII}

We now prove Proposition~\ref{prop:sketch-typeII}. Put $M=X/N$.
Since $n\sim N$ and $mn<X$, we have $m<10M$.
Before separating the generic and exceptional frequencies, we sum
over the frequencies corresponding to the lower digits. We use
the resulting congruence in Lemma~\ref{lem:ii-approx}.

\subsection{The lower digits}
Write $N=X^\theta$ and put
\begin{align*}
 s=\max\{0,1.9\theta-0.8025\},\qquad
 B=10^{\lfloor sk\rfloor},\qquad Y=X/B.
\end{align*}
Thus $B\leq X^{0.1475}$ and $Y\geq X^{0.8525}$. We put
\begin{align*}
 c=\frac{\log(10/9)}{\log 10},\qquad
 \rho=\frac{\#\mathcal A(B)}B=B^{-c}.
\end{align*}
Write each frequency $h<X$ as $h=a+tY$, with $0\leq a<Y$ and
$0\leq t<B$. For $\mathcal U\subseteq[0,Y)\cap\mathbb Z$ write
\begin{align*}
 \Sigma(\mathcal U)=\frac1{X\#\mathcal A}
 \sum_{a\in\mathcal U}\ \sum_{\substack{0\leq t<B\\a+tY\notin\mathcal M}}
 S_{\mathcal A}\left(\frac{a+tY}X\right)
 \sum_{n\sim N}\alpha_n\sum_{m<X/n}\beta_m
 e\left(\frac{-(a+tY)nm}X\right).
\end{align*}
Thus it suffices to show that
$\Sigma(\mathbb Z\cap[0,Y))\ll_A(\log X)^{-A}$.
In order to complete the sum over $t$ we first consider those
$a<Y$ for which
\begin{align*}
 \frac aY=\frac bq+\nu,\qquad (b,q)=1,\qquad
 q(1+Y|\nu|)\leq X^{1/25}.
\end{align*}
Denote this set by $\mathcal P$. If $h\in\mathcal M$, then
$a/Y=Bh/X-t$. Reducing the resulting fraction gives $a\in\mathcal P$,
since
$(\log X)^C(1+(\log X)^C)\leq X^{1/25}$.

\begin{lemma}\label{lem:projected}
We have $\Sigma(\mathcal P)\ll_A(\log X)^{-A}$.
\end{lemma}

\begin{proof}
For $a\in\mathcal P$ we have $h/X=(b+tq)/(Bq)+\nu/B$.
Reducing the fraction and relabelling, we obtain, for $h\notin\mathcal M$,
\begin{align*}
 \frac hX=\frac bq+\nu,\qquad (b,q)=1,\qquad
 (\log X)^C<q(1+X|\nu|)\leq BX^{1/25}\leq X^{0.19}.
\end{align*}
Write $q=dq_2$, with $d\mid X$ and $(q_2,10)=1$. Fix $d$ and
divide the sum into ranges $q_2\sim Q_2$ and $1+X|\nu|\sim E$,
where $Q_2$ and $E$ are powers of ten. Applying Cauchy's inequality
in $m$ and summing the resulting geometric progressions, we obtain
\begin{align}\label{eq:ii-rational}
 \left|\sum_{n\sim N}\alpha_n\sum_{m<X/n}\beta_m
 e\left(\frac{-hnm}X\right)\right|^2
 \ll X\sum_{|j|\leq N}\min\{M,\|jh/X\|^{-1}\}
 \ll \frac{X^2\log X}{qE}.
\end{align}
Here $\min\{M,\|\alpha\|^{-1}\}=M$ if $\alpha$ is an integer.
To see the second bound, note that $qN|\nu|=o(1)$, so $\|jh/X\|\gg\|jb/q\|$ when $q\nmid j$.
These terms contribute $\ll(N+q)\log X$ to the sum over $j$.
For $q\mid j$ we have $\|jh/X\|=|j\nu|$. Their contribution is
$\ll M+X\log X/(qE)$, using the bound $M$ for each term if $E\leq10$.
This gives \eqref{eq:ii-rational} since $qE\ll N\leq M$.

Let $D$ be the power of ten for which $d\sim D$.
Since $DE\ll dQ_2E\ll X^{0.19}$, Lemma~\ref{lem:maynard-alternative}
with $Y=X$ and $q_1=Q_1=1$ gives
\begin{align*}
 \sum_h F_X\left(\frac hX\right)
 &\leq S(d,1,Q_2,E,X)\\
 &\ll (DE)^{27/77} Q_2^{2/21}
       +\frac{D^{3/2}E^{5/6}Q_2^2}{X^{10/21}}
 \ll (dQ_2E)^{27/77}.
\end{align*}
Combining this with \eqref{eq:ii-rational} and summing over the
$O((\log X)^4)$ choices of $d,Q_2,E$, we obtain
\begin{align*}
 |\Sigma(\mathcal P)|\ll(\log X)^{9/2-23C/154}
 \ll_A(\log X)^{-A}.
\end{align*}
\end{proof}

For $a\notin\mathcal P$ the sum over $t$ is complete.
Let $[v]_B$ denote the least non-negative residue of $v\bmod B$.

\begin{lemma}\label{lem:lower-digits}
For $v\in\mathbb Z$ and $r=[v]_B$ we have
\begin{align*}
 \sum_{0\leq t<B}S_{\mathcal A}\left(\frac{a+tY}X\right)
 e\left(-\frac{v(a+tY)}X\right)
 =B\mathbf1_{\mathcal A(B)}(r)S_{\mathcal A(Y)}(a/Y)
 e\left(-\frac{a(v-r)}X\right).
\end{align*}
\end{lemma}

\begin{proof}
Writing each element of $\mathcal A$ as $Bj+u$, with
$j\in\mathcal A(Y)$ and $u\in\mathcal A(B)$, gives
\begin{align*}
 S_{\mathcal A}(\theta)=S_{\mathcal A(B)}(\theta)S_{\mathcal A(Y)}(B\theta),
\end{align*}
as in \cite[\S3]{Maynard2022}. Taking normalised absolute values
gives \cite[(10.3)]{Maynard2019}.
At $\theta=(a+tY)/X$ the second factor is $S_{\mathcal A(Y)}(a/Y)$.
Expanding the first and summing over $t$ gives
$\sum_{0\leq t<B}e((u-v)t/B)=B\mathbf1_{u=r}$, as required.
\end{proof}

\subsection{Generic frequencies}
As in \cite[Lemma~12.2]{Maynard2019}, put
\begin{align*}
 \mathcal E=\left\{0\leq a<Y:
 F_Y\left(\frac aY\right)\geq Y^{-23/80}\right\}.
\end{align*}
Summing the bound of Lemma~\ref{lem:maynard-moment} over powers of
ten on either side of $Y^{23/80}$ and using Parseval's identity
for the last equality, we obtain
\begin{align}\label{eq:ii-moments}
 \sum_{a\in\mathcal E}F_Y(a/Y)\ll Y^{23/80},\qquad
 \sum_{\substack{a<Y\\a\notin\mathcal E}}F_Y(a/Y)^2\ll Y^{-\sigma},
 \qquad \sum_{a<Y}F_Y(a/Y)^2=Y^c,
\end{align}
where $\sigma=(2-235/154)(23/80)-59/433>0$.

Let $\mathcal U$ be the complement of $\mathcal P\cup\mathcal E$
in $[0,Y)\cap\mathbb Z$. Writing $mn=Bj+r$ and using
$\tau(mn)\leq X^{o(1)}$, we obtain from Lemma~\ref{lem:lower-digits}
\begin{align*}
 |\Sigma(\mathcal U)|
 &\leq \frac{X^{o(1)}}{Y}
 \sum_{0\leq j<Y}\left|\sum_{a\in\mathcal U}
 \frac{S_{\mathcal A(Y)}(a/Y)}{\#\mathcal A(Y)}e(-aj/Y)\right|\\
 &\leq X^{o(1)}\left(\sum_{a\in\mathcal U}F_Y(a/Y)^2\right)^{1/2}
 \ll X^{o(1)}Y^{-\sigma/2},
\end{align*}
by Cauchy's inequality and Parseval's identity.

\subsection{The exceptional frequencies}
We retain the congruence modulo $B$ in the following estimate.

\begin{lemma}\label{lem:ii-congruence}
We have
\begin{align*}
 |\Sigma(\mathcal E\setminus\mathcal P)|^2
 &\ll\frac{B X^{o(1)}}{\rho MN^2}
 \sum_{a_1,a_2\in\mathcal E\setminus\mathcal P}F_Y(a_1/Y)F_Y(a_2/Y)\\
 &\qquad{}\times
 \sum_{\substack{n_1,n_2\sim N\\n_1\equiv n_2\pmod B}}
 \min\left\{M,\left\|\frac{n_1a_1-n_2a_2}{X}\right\|^{-1}\right\}.
\end{align*}
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:lower-digits} with $v=mn$ and group the
$n$ according to $n\equiv u\pmod B$. Then $r=[mu]_B$. To separate
$e(ar/X)$ use
\begin{align*}
 e(xz)=1+2\pi i\int_0^1 xe(xt)\mathbf1_{t<z}\,dt,
 \qquad x=a/Y,\quad z=r/B.
\end{align*}
Writing $S_{\mathcal A(Y)}(a/Y)/\#\mathcal A(Y)$ as a
$1$-bounded factor times $F_Y(a/Y)$, we apply Cauchy's inequality
in $(m,u)$ as in \cite[Lemma~13.1]{Maynard2019}. This gives
\begin{align*}
 \rho X|\Sigma(\mathcal E\setminus\mathcal P)|\ll\sup\Sigma_1^{1/2}\Sigma_2^{1/2},
\end{align*}
where the supremum is over $|\beta_{m,u}|\leq\mathbf1_{\mathcal A(B)}([mu]_B)$
and $|\gamma_a|\leq1$, with
\begin{align*}
 \Sigma_1&=\sum_{m<10M}\sum_{0\leq u<B}|\beta_{m,u}|^2
 \leq\#\mathcal A(B)\sum_{m<10M}(m,B)
 \leq10M\rho B\tau(B),\\
 \Sigma_2&=\sum_{m<10M}\sum_{0\leq u<B}
 \left|\sum_{a\in\mathcal E\setminus\mathcal P}\sum_{\substack{n\sim N\\n\equiv u\pmod B\\mn<X}}
 \alpha_n\gamma_a F_Y\left(\frac aY\right)e\left(\frac{-anm}X\right)\right|^2.
\end{align*}
Indeed, $mu\equiv r\pmod B$ has at most $(m,B)$ solutions in $u\bmod B$.
On expanding $\Sigma_2$, the sum over $u$ imposes
$n_1\equiv n_2\pmod B$. Summing the geometric progression over
$m<X/\max\{n_1,n_2\}$ gives the result.
\end{proof}

For $M^{-1}\leq\delta\leq1$ let $Z=Z(a_1,a_2,\delta)$ count the
triples $\mathbf n\in\mathbb Z^3$ satisfying
\begin{align}\label{eq:ii-points}
 n_1,n_2\sim N,\qquad n_1\equiv n_2\pmod B,\qquad
 |n_1a_1-n_2a_2-n_3X|\leq\delta X.
\end{align}
Following \cite[(13.3)]{Maynard2019}, put
\begin{align*}
 \mathcal G(K,\delta)=\{(a_1,a_2)\in(\mathcal E\setminus\mathcal P)^2:
 Z(a_1,a_2,\delta)\geq\delta KN^2/B\}.
\end{align*}
Set $r_0=0.576-0.529s$. On dividing the distances in
Lemma~\ref{lem:ii-congruence} into dyadic ranges, the innermost
sum is $\ll\sum_\delta Z/\delta$, where the first range includes
all distances at most $1/M$. For each $\delta$ the pairs with
$Z\leq\delta MN^2X^{-r_0}/B$ contribute to the bound for
$|\Sigma(\mathcal E\setminus\mathcal P)|^2$ at most
\begin{align*}
 \ll X^{o(1)}\rho^{-1}Y^{23/40}X^{-r_0}
 \ll X^{-0.001+o(1)}
\end{align*}
by \eqref{eq:ii-moments}, since $c<0.046$.

For the remaining pairs choose a power of two $K$ such that
$\delta KN^2/B\leq Z<2\delta KN^2/B$. There are $O(\log X)$
choices of $K$ for each $\delta$. Since $Z\ll N^2/B$, we have
\begin{align}\label{eq:ii-parameters}
 X^{0.001}\ll MX^{-r_0}\ll K\ll\delta^{-1},\qquad
 \frac X{NK}\ll X^{r_0}\ll Y^{0.585},\qquad
 \frac{BX}{N^2K}\ll X^{0.256}.
\end{align}
For the bounds involving $r_0$ it suffices to check
$\theta=8/25,321/760,1/2$, since $s$ is affine on either side
of $321/760$.
The contribution of each such range is
\begin{align}\label{eq:ii-goal}
 \ll\frac{NKX^{o(1)}}{\rho X}
 \sum_{(a_1,a_2)\in \mathcal G(K,\delta)} F_Y(a_1/Y)F_Y(a_2/Y).
\end{align}

We use the argument of \cite[Lemma~13.2]{Maynard2019} for the lattice
\begin{align*}
 \Lambda=\left\{\left(\frac{n_1}N,\frac{n_2}N,
 \frac{n_1a_1-n_2a_2-n_3X}{\delta X}\right):
 \mathbf n\in\mathbb Z^3,\ n_1\equiv n_2\pmod B\right\}.
\end{align*}
Let $U$ be the span of the images of the points in \eqref{eq:ii-points}.
These images have Euclidean norm at most $\sqrt3$, whence
\begin{align}\label{eq:ii-det}
 \det(\Lambda\cap U)\ll Z^{-1}.
\end{align}
Indeed, for a Minkowski-reduced basis $\mathbf v_i$ of $\Lambda\cap U$ we have
$\|\mathbf v_i\|_2\ll1$ since the points span $U$, and
$Z\ll\prod_i\|\mathbf v_i\|_2^{-1}\asymp\det(\Lambda\cap U)^{-1}$,
as in \cite[\S5]{Maynard2019}. Since $\det\Lambda=B/(\delta N^2)$,
if $\dim U=3$ we would have $Z\ll\delta N^2/B$ and hence $K\ll1$,
contrary to \eqref{eq:ii-parameters}.
As in \cite[Propositions~13.3 and 13.4]{Maynard2019}, denote the
sets of pairs in $\mathcal G(K,\delta)$ with $\dim U=2$ and $\dim U=1$
by $\mathcal B_1(N,K,\delta)$ and $\mathcal B_2(N,K,\delta)$,
respectively.

\subsection{Pairs generating a lattice}
We adapt \cite[Lemma~14.1]{Maynard2019} to the lattice above.
The congruence in \eqref{eq:ii-points} allows us to divide the
determinant giving the common denominator by $B$.

\begin{lemma}\label{lem:ii-approx}
For $(a_1,a_2)\in\mathcal B_1$ there are integers $b_1,b_2,q$ with
\begin{align*}
 1\leq q\ll\frac X{NK},\qquad
 \frac{a_i}Y=\frac{b_i}q+\nu_i,\qquad
 |\nu_i|\ll\frac B{NKq}\quad(i=1,2).
\end{align*}
In particular, $X/(NK)\gg X^{1/25}$ if $\mathcal B_1$ is nonempty.
\end{lemma}

\begin{proof}
Let $\mathbf n,\mathbf n'$ correspond to a basis of $\Lambda\cap U$.
Put $\xi=(n_1a_1-n_2a_2)/X-n_3$ and define $\xi'$ similarly.
By \eqref{eq:ii-det} the components of the cross product give
\begin{align*}
 |\Delta|=|n_1n'_2-n_2n'_1|&\ll N^2/Z\ll B/(\delta K),\\
 |n_i\xi'-n'_i\xi|&\ll N\delta/Z\ll B/(NK)\quad(i=1,2).
\end{align*}
If $\Delta=0$, the two expressions in the second line are integers
of size $o(1)$. All the minors of $\mathbf n,\mathbf n'$ would
then vanish. Thus $\Delta\neq0$. Since both basis vectors satisfy
the congruence in \eqref{eq:ii-points}, we have $B\mid\Delta$.
It follows that $q=|\Delta|/B\ll1/(\delta K)\leq X/(NK)$ and
$\|qa_i/Y\|=\|\Delta a_i/X\|\ll B/(NK)$. The last assertion follows
from $a_i\notin\mathcal P$ on reducing either fraction.
\end{proof}

\begin{lemma}\label{lem:ii-lattice}
We have
\begin{align*}
 \sum_{(a_1,a_2)\in\mathcal B_1}F_Y(a_1/Y)F_Y(a_2/Y)
 \ll\frac{X^{1-1/100+o(1)}}{NK}.
\end{align*}
\end{lemma}

\begin{proof}
We follow the proof of \cite[Lemma~14.3]{Maynard2019} with $Y$ in
place of $X$. Since $X/(NK)$ may exceed $Y^{23/40}$, we give the estimates
for the resulting sums.
We may assume that $(b_1,b_2,q)=1$ in Lemma~\ref{lem:ii-approx}.
Put $g_i=(b_i,q)$ and $b_i'=b_i/g_i$. Then $(g_1,g_2)=1$.
By symmetry we may suppose that $g_1\leq g_2$.
Let $\mathcal V=\{2^u5^v:u,v\in\mathbb Z_{\geq0}\}$ and write
\begin{align*}
 g_1=d_1g'_1,\qquad q/(g_1g_2)=d_0q',\qquad
 (q'g'_1,10)=1,\qquad d_0,d_1\in\mathcal V.
\end{align*}
The two approximations in lowest terms are
\begin{align*}
 \frac{a_1}Y=\frac{b_1'}{d_0q'g_2}+\nu_1,\qquad
 \frac{a_2}Y=\frac{b_2'}{d_0d_1q'g'_1}+\nu_2.
\end{align*}
Fix $d_i\sim D_i$ and take $q'\sim Q_1$, $g'_1\sim G_1$,
$g_2\sim G_2$. With $Q_0=Q_1G_1G_2D_0D_1$, enlarge
the two ranges for $|\nu_i|$ to $[0,E_0/Y]$, where
\begin{align*}
 G_1D_1\ll G_2,\qquad Q_0\ll\frac X{NK},\qquad
 E_0\asymp\frac X{NKQ_0}.
\end{align*}
All range parameters are powers of ten at least one.

For fixed $d_0,d_1$ we use $S_1,S_2,S_3$ as in
\cite[(14.3), (14.4), (14.7)]{Maynard2019}, with $Y$ in place of $X$.
In the notation of Lemma~\ref{lem:maynard-alternative} we have
\begin{align*}
 S_1&=\sup_{\substack{q'\sim Q_1\\(q',10)=1}}
 S(d_0d_1,q',G_1,E_0,Y),\\
 S_2&=\sum_{\substack{q'\sim Q_1\\(q',10)=1}}\sum_{g_2\sim G_2}
 \sum_{\substack{0\leq b'_1<d_0q'g_2\\(b'_1,d_0q'g_2)=1}}
 \sum_{\substack{|\nu_1|\leq E_0/Y\\Y(b'_1/(d_0q'g_2)+\nu_1)\in\mathbb Z}}
 F_Y\left(\frac{b'_1}{d_0q'g_2}+\nu_1\right),\\
 S_3&=\sum_{a_1\in\mathcal E}F_Y\left(\frac{a_1}Y\right)N(a_1,d_0).
\end{align*}
Here $N(a_1,d_0)$ counts the $q'\sim Q_1$ for which the first
approximation holds with some $g_2\sim G_2$, $(b'_1,d_0q'g_2)=1$
and $|\nu_1|\leq E_0/Y$. For fixed $q'$ the sum over $a_2$ is
bounded by $S_1$. Summing over all representations of $a_1$, or
counting each $a_1\in\mathcal E$ only once for each $q'$, bounds
the contribution by $\min(S_1S_2,S_1S_3)$. There are
$(\log X)^{O(1)}$ choices of the ranges and of $d_0,d_1$.

By Lemmas~\ref{lem:maynard-hybrid} and~\ref{lem:maynard-alternative},
as in \cite[(14.8)--(14.11)]{Maynard2019}, we obtain
\begin{align*}
 S_1&\ll (Q_0E_0)^{27/77},\\
 S_1&\ll (D_0D_1E_0)^{27/77}(Q_1G_1^2)^{1/21}
       +\frac{Q_1G_1^2(D_0D_1)^{3/2}E_0^{5/6}}{Y^{10/21}},\\
 S_2&\ll X^{o(1)}\left\{\left(\frac{Q_0^2E_0}{D_0D_1}\right)^{27/77}
                +\frac{Q_0^2E_0}{D_0D_1Y^{50/77}}\right\},\\
 S_3&\ll X^{o(1)}Y^{23/80}\left(1+\frac{Q_0^2E_0}{D_0D_1Y}\right).
\end{align*}
Indeed, apply Lemma~\ref{lem:maynard-hybrid} with $d=d_0d_1q'$
and $d=d_0$, respectively, using
\begin{align*}
 D_0D_1E_0Q_1G_1^2\ll Q_0E_0=o(Y),\qquad
 D_0E_0Q_1^2G_2^2\leq Q_0^2E_0/(D_0D_1).
\end{align*}
The second bound for $S_1$ follows from
Lemma~\ref{lem:maynard-alternative} with $d=d_0d_1$, $q_1=q'$ and
$Q_2=G_1$, taking $D\asymp D_0D_1$ so that $d\sim D$.
In $S_2$ and $S_3$ each denominator $d_0q'g_2$ occurs at most
$\tau(q'g_2)=X^{o(1)}$ times. For $S_3$ use \eqref{eq:ii-moments}
and the spacing $\gg(D_0Q_1^2G_2^2)^{-1}$ of the distinct reduced
fractions.

If the first term in the second bound for $S_1$ dominates, then
\begin{align*}
 S_1S_2\ll X^{o(1)}
 \left((Q_0E_0)^{54/77+1/21}
       +\frac{(Q_0E_0)^{2+1/21}}{Y^{50/77}}\right).
\end{align*}
Otherwise, since $G_1\ll G_2$, we have
\begin{align*}
 S_1\ll\min\left((Q_0E_0)^{27/77},
       \frac{Q_0E_0(D_0D_1)^{1/2}}{Y^{10/21}}\right).
\end{align*}
For the first term in $S_2$ take the geometric mean of these bounds
with weights $1/3$ and $2/3$. Since $27/77>1/3$ and
$50/77+10/21>9/8$, this gives
\begin{align*}
 S_1S_2&\ll X^{o(1)}
 \left(\frac{(Q_0E_0)^{49/33}}{Y^{20/63}}
       +\frac{(Q_0E_0)^3}{Y^{9/8}}\right),\\
 S_1S_3&\ll X^{o(1)}Y^{23/80}
 \left((Q_0E_0)^{27/77}+\frac{(Q_0E_0)^3}{Y^{1+10/21}}\right).
\end{align*}
Taking weights $0.23$ and $0.77$ gives
\begin{align*}
 \min\left(\frac{(Q_0E_0)^3}{Y^{9/8}},
           Y^{23/80}(Q_0E_0)^{27/77}\right)
 \leq (Q_0E_0)^{0.96}Y^{-0.037375}.
\end{align*}
Thus in either case, since $X^{1/25}\ll Q_0E_0\asymp X/(NK)\ll Y^{0.585}$,
\begin{align*}
 \min(S_1S_2,S_1S_3)
 &\ll X^{o(1)}Q_0E_0\left((Q_0E_0)^{54/77+1/21-1}+Y^{-0.018}\right)
 \ll\frac{X^{1-1/100+o(1)}}{NK},
\end{align*}
as $54/77+1/21<3/4$ and $Y\geq X^{0.8525}$. This proves the lemma.
\end{proof}

\subsection{Pairs generating a line}
For the pairs in $\mathcal B_2$ we retain the weights $F_Y(a_i/Y)$
and use Parseval's identity modulo $X$.

\begin{lemma}\label{lem:ii-line}
We have
\begin{align*}
 \sum_{(a_1,a_2)\in\mathcal B_2}F_Y(a_1/Y)F_Y(a_2/Y)
 \ll X^{o(1)}\left(\frac{BX}{N^2K}\right)^2Y^c.
\end{align*}
\end{lemma}

\begin{proof}
As in the proof of \cite[Lemma~15.1]{Maynard2019}, take a primitive
integer vector $\mathbf v$ on the line containing the triples
in \eqref{eq:ii-points}, with $v_1,v_2>0$. These triples are
distinct positive multiples of $\mathbf v$, so the largest
multiplier is at least $Z$. Hence
\begin{align*}
 v_1,v_2\leq N/Z,\qquad
 |v_1a_1-v_2a_2-v_3X|\leq\delta X/Z.
\end{align*}
Since $\delta\geq N/X$ and $Z\geq\delta KN^2/B$, both upper bounds
are at most $V=C_1BX/(N^2K)$ for an absolute constant $C_1$.
If $V<1$, then $\mathcal B_2$ is empty. We may therefore suppose $V\geq1$.

Put
\begin{align*}
 J=\lfloor X/(4V)\rfloor,\qquad
 S(\ell)=\sum_{a\in\mathcal E\setminus\mathcal P}F_Y(a/Y)e(\ell a/X).
\end{align*}
We use the normalised Fej\'er kernel in the form
\begin{align*}
 \left|\frac1J\sum_{0\leq j<J}e(jt)\right|^2
 =\frac1J\sum_{|\ell|<J}\left(1-\frac{|\ell|}J\right)e(\ell t)
 \geq\frac4{\pi^2}\qquad(\|t\|\leq V/X).
\end{align*}
Using this non-negative kernel with $t=(v_1a_1-v_2a_2)/X$ and
summing over $1\leq v_1,v_2\leq V$ and $a_1,a_2\in\mathcal E\setminus\mathcal P$, we get
\begin{align*}
 \sum_{(a_1,a_2)\in\mathcal B_2}F_Y(a_1/Y)F_Y(a_2/Y)
 \ll\frac1J\sum_{|\ell|<J}\left|\sum_{1\leq v\leq V}S(\ell v)\right|^2.
\end{align*}
By \eqref{eq:ii-moments} and \eqref{eq:ii-parameters}, the term
$\ell=0$ is $\ll V^3Y^{23/40}/X\ll V^2$.
For $\ell\ne0$ we have $0<|\ell v|<X/4$, and each product occurs
at most $X^{o(1)}$ times. Cauchy's inequality and Parseval's
identity bound the remaining terms by
\begin{align*}
 \frac VJ\sum_{0<|\ell|<J}\sum_{1\leq v\leq V}|S(\ell v)|^2
 \ll X^{o(1)}\frac{V^2}X\sum_{0\leq j<X}|S(j)|^2
 \leq X^{o(1)}V^2Y^c.
\end{align*}
This proves the lemma.
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:sketch-typeII}]
By Lemmas~\ref{lem:ii-lattice} and \ref{lem:ii-line}, the quantity
in \eqref{eq:ii-goal} is
\begin{align*}
 \ll X^{o(1)}\left(B^cX^{-1/100}
                  +\frac{B^2X^{1+c}}{N^3K}\right)
 \ll X^{-0.003+o(1)}.
\end{align*}
Indeed, $cs<0.007$ and $2s+r_0+c-2\theta\leq-0.018$ throughout
$8/25\leq\theta\leq1/2$. Summing over $K$ and $\delta$ and including
the smaller values of $Z$, we obtain
$|\Sigma(\mathcal E\setminus\mathcal P)|^2\ll X^{-0.001+o(1)}$.
Combining this with the bound for $\Sigma(\mathcal U)$ and
Lemma~\ref{lem:projected} gives \eqref{eq:sketch-typeII}.
\end{proof}

\section{Proof of Theorem~\ref{mainthm}}\label{sec:proof}

Put $U=X^{8/25}$ and write $f_{\leq U}(n)=f(n)\mathbf1_{n\leq U}$
and $f_{>U}=f-f_{\leq U}$. We use Vaughan's identity in the form
\begin{align*}
 \Lambda=\Lambda_{\leq U}+\mu_{\leq U}*\log
 -(\mu_{\leq U}*\Lambda_{\leq U})*\mathbf1
 +\mu_{>U}*(\Lambda_{>U}*\mathbf1).
\end{align*}
On the minor arcs the first term contributes
$\ll(U\#\mathcal A)^{1/2}\log X$ by Cauchy's inequality and Parseval's identity.
Since
\begin{align*}
 |(\mu_{\leq U}*\Lambda_{\leq U})(d)|\leq\log d,\qquad
 0\leq(\Lambda_{>U}*\mathbf1)(m)\leq\log m,
\end{align*}
we apply Proposition~\ref{typeI} with $D=U^2=X^{16/25}$ to the next
two terms. The factor $\log m$ is removed by partial summation,
since the geometric sum bound in \S\ref{sec:major-arcs} holds for
every initial segment.

In the last term both variables exceed $U$. Split the variable
carrying $\mu$ at $X^{1/2}$ and interchange the variables in the
upper range. On dividing the convolution weight by $\log X$, we
can apply Proposition~\ref{prop:sketch-typeII} to each of the
$O(\log X)$ ranges $n\sim N$ with $U\leq N\leq X^{1/2}$.
Taking $A=4$ in both propositions gives
\begin{align*}
 \frac1X\sum_{\substack{a<X\\a\notin\mathcal M}}
 S_{\mathcal A}\left(\frac aX\right)S_\Lambda\left(-\frac aX\right)
 \ll\frac{\#\mathcal A}{(\log X)^2}.
\end{align*}
Hence by orthogonality and Proposition~\ref{prop:major-arcs},
\begin{align*}
 \sum_{\substack{n\in\mathcal A\\n\geq1}}\Lambda(n)
 =\kappa_{\mathcal A}\#\mathcal A
 +O\left(\frac{\#\mathcal A}{(\log X)^2}\right).
\end{align*}
The higher prime powers contribute $O(X^{1/2}\log^2 X)$.
By Maynard's upper bound \cite{Maynard2019},
\begin{align*}
 \sum_{p\in\mathcal A}\log\frac Xp
 \leq(\log 10)\sum_{j=1}^k\#\{p\in\mathcal A:p<10^j\}
 \ll\sum_{j=1}^k\frac{9^j}j
 \ll\frac{\#\mathcal A}{\log X}.
\end{align*}
Dividing by $\log X$ now gives \eqref{mainresult}.\qed

\end{document}